\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Free}{\mathcal{F}}

\begin{document}
\title{The maximal order-index of matrices over noncommutative inclines}
\hypersetup{pdftitle={The maximal order-index of matrices over noncommutative inclines},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 29 December 2026}
\maketitle

\begin{abstract}
Cao, Kim, and Roush (1984) asked whether every $3 \times 3$ matrix $X$ over any incline---even a noncommutative one---satisfies $X^{11} \le X^5$. Han and Sin (2015) proved $X^{11} \le X^5$ for all $3 \times 3$ matrices over commutative inclines, leaving the noncommutative question open, while Han and Li (2007) had shown that the maximal order-index of $n \times n$ matrices over commutative inclines is $(n-1)^2 + 1$. We resolve the noncommutative problem completely: for every integer $n \ge 2$ and every $s \ge 1$, there exists $d \ge 1$ such that $X^{s+d} \le X^s$ holds universally for all $n \times n$ matrices $X$ over all noncommutative inclines if and only if $s \ge n(n-1)$. In particular, at $n = 3$, the threshold is $6 > 5$, so $X^{11} \le X^5$ fails in general over noncommutative inclines, answering the Cao--Kim--Roush / Han--Sin question negatively. Via the free noncommutative incline, the universal matrix power inequality $X^r \le X^s$ is equivalent to a combinatorial walk-shortening property: every length-$r$ walk on $n$ vertices contains a length-$s$ walk with the same endpoints whose edge list is a scattered subsequence of the original edge list. The lower bound uses an explicit walk on $\mathbb{Z}/n\mathbb{Z}$ with $n-1$ skip edges, and the upper bound uses pigeonhole repetition of a simple closed walk together with a zero-sum-modulo-$d$ deletion and cycle-rotation argument. The main theorems are formalized and verified in Lean 4.
\end{abstract}

\section{Introduction}

An \emph{incline} (introduced by Cao, Kim, and Roush~\cite{ckr}) is an additively idempotent semiring $(S, +, \cdot)$ (not necessarily commutative in multiplication, and in~\cite{ckr,hs} not required to possess additive or multiplicative identities) satisfying the incline inequalities
\begin{equation}\label{eq:incline}
a + ab = a \quad\text{and}\quad a + ba = a \qquad (a,b \in S).
\end{equation}
Equivalently, under the natural semilattice partial order $a \le b \iff a + b = b$, addition is the join $a + b = a \vee b$, multiplication distributes over addition and is monotone in each variable, and every product lies below both of its factors: $ab \le a$ and $ab \le b$. Prototypical commutative examples include Boolean algebras, fuzzy algebras, and distributive lattices; see the survey~\cite{kr}.

For an $n \times n$ matrix $X = (x_{ij})$ over an incline $S$, matrix multiplication $(XY)_{ij} = \sum_{k=1}^n x_{ik} y_{kj}$ and entrywise order $X \le Y \iff (\forall i,j,\, x_{ij} \le y_{ij})$ make $M_n(S)$ a partially ordered semigroup (with powers $X^1 = X$, $X^{k+1} = X \cdot X^k$). An element $X$ has \emph{order-index} at most $s$ if there exists an integer $d \ge 1$ such that $X^{s+d} \le X^s$; the least such $s \ge 1$ is the order-index of $X$, and the least such $d \ge 1$ is its order-period~\cite{ckr,hs}.

In their 1984 monograph, Cao, Kim, and Roush~\cite[Section~5.5, fourth open problem]{ckr} asked:
\begin{quote}
\emph{For $3 \times 3$ matrices over any incline (even noncommutative) is $X^5 \ge X^{11}$?}
\end{quote}
Han and Li~\cite{hl04} studied indices and periods of incline matrices; for \emph{commutative} inclines, Han and Li~\cite{hl07} (as quoted in~\cite{hs}) established that every $n \times n$ matrix satisfies $X^{k+d} \le X^k$ for $k = (n-1)^2 + 1$ and sufficiently large multiples $d$ of $\operatorname{lcm}(1,\dots,n)$; at $n=3$ this gives order-index at most $5$. Han and Sin~\cite{hs} subsequently proved $X^{11} \le X^5$ for all $3 \times 3$ matrices over commutative inclines, and explicitly left the noncommutative $3 \times 3$ question open at the end of~\cite{hs}.

In this note we determine the exact universal threshold for matrices over arbitrary (not necessarily commutative) inclines.

\begin{theorem}[Maximal order-index over noncommutative inclines]\label{thm:main}
Let $n \ge 2$ and $s \ge 1$ be integers. There exists an integer $d \ge 1$ such that
\[
X^{s+d} \le X^s
\]
holds for every incline $S$ and every matrix $X \in M_n(S)$ if and only if $s \ge n(n-1)$.
\end{theorem}

At $n=1$, every $1 \times 1$ matrix satisfies $x^{s+d} \le x^s$ for all $s, d \ge 1$ directly from $ab \le a$. For $n \ge 2$, the noncommutative threshold $n(n-1)$ strictly exceeds the commutative threshold $(n-1)^2 + 1$ as soon as $n \ge 3$ (since $n(n-1) - ((n-1)^2 + 1) = n - 2$). Setting $n = 3$, $s = 5$, and $d = 6$ gives a negative answer to the Cao--Kim--Roush / Han--Sin open problem:

\begin{corollary}\label{cor:3x3}
There exist a noncommutative incline $S$ and a matrix $X \in M_3(S)$ for which $X^{11} \not\le X^5$. In fact, there exists a single generic $3 \times 3$ matrix $X$ over the free noncommutative incline on $9$ generators such that $X^{5+d} \not\le X^5$ for every $d \ge 1$.
\end{corollary}

\begin{remark}[Inclines with and without $0$ and $1$]
The classical definition in~\cite{ckr,hs} does not assume an additive zero $0$ or multiplicative identity $1$, whereas our Lean~4 formalization defines \texttt{Incl.Incline} as an \texttt{IdemSemiring} (having $0$ and $1$) satisfying $ab \le a$ and $ab \le b$. For positive matrix powers $r, s \ge 1$, the universal validity of $X^r \le X^s$ is identical over both classes. Indeed, any incline $L$ (with or without $0$ and $1$) embeds into a unital incline $L^{0,1} = L \sqcup \{0, 1\}$ by adjoining a new bottom element $0$ ($0 + x = x + 0 = x$, $0 \cdot x = x \cdot 0 = 0$) and a new top identity $1$ ($1 + x = x + 1 = 1$, $1 \cdot x = x \cdot 1 = x$). Distributivity of $L^{0,1}$ on terms involving $1$ follows directly from the incline identities in $L$: for $x, z \in L$, $x(1 + z) = x \cdot 1 = x = x + xz$ and $(1 + z)x = 1 \cdot x = x = x + zx$. The inclusion $L \hookrightarrow L^{0,1}$ preserves $+$ and $\cdot$, so for every $X \in M_n(L)$ and every $r \ge 1$, the entries of $X^r$ in $M_n(L^{0,1})$ coincide with their images from $M_n(L)$. Hence universal validity over unital inclines with zero implies universal validity over all inclines. Conversely, the nonempty words in the free noncommutative incline $\Free(A)$ of Section~\ref{sec:walk} form an incline without $0$ or $1$ on which the generic matrix $G$ satisfies the exact same positive-power inequalities, so every failure of $X^r \le X^s$ occurs already in the non-unital class. (The $s = 0$ case of \texttt{Incl.max\_order\_index} in the Lean file is meaningful only in the unital setting; Theorem~\ref{thm:main} restricts to $s \ge 1$ to match~\cite{ckr,hs}.)
\end{remark}

\section{Walk-shortening characterization}\label{sec:walk}

Let $V$ be a finite vertex set of size $n$. A \emph{walk} of length $r \ge 0$ on $V$ is a sequence of vertices $W = (v_0, v_1, \dots, v_r)$ (loops and repeated edges are allowed); its \emph{edge list} is the sequence of directed pairs $E(W) = ((v_0, v_1), (v_1, v_2), \dots, (v_{r-1}, v_r))$ of length $r$. We write $W = (i, \ell)$ where $i = v_0$ is the start vertex and $\ell = (v_1, \dots, v_r)$ is the list of subsequent vertices, and $\operatorname{end}(W) = v_r$.

\begin{definition}\label{def:kept}
A walk $W'$ on $V$ is a \emph{kept subwalk} of a walk $W$ if $W'$ and $W$ have the same start vertex, the same end vertex, and $E(W')$ is a (not necessarily contiguous) subsequence of $E(W)$. We write $\operatorname{Shortens}(V, r, s)$ for the statement that every walk of length $r$ on $V$ admits a kept subwalk of length $s$.
\end{definition}

Over a commutative incline, reordering factors in a monomial does not change its value, so~\cite{hs} uses an unordered multiplicity condition (``reduction''). Without commutativity, the relative order of edges must be preserved, which replaces multiset inclusion by subsequence inclusion.

To prove equivalence with matrix powers, let $A$ be any alphabet and define the \emph{free noncommutative incline} $\Free(A)$ to be the set of upward-closed subsets $U \subseteq A^*$ under the scattered-subsequence partial order $\preceq$ (meaning $w \in U$ and $w \preceq v \implies v \in U$). Order $\Free(A)$ by inclusion ($U \le V \iff U \subseteq V$), with $0 = \emptyset$, $1 = A^*$, addition $U + V = U \cup V$, and multiplication $U \cdot V = \{uv : u \in U,\, v \in V\}$. Because $u \preceq x$ and $v \preceq y$ iff $uv$ splits into subsequences of $x$ and $y$, $U \cdot V$ is again upward closed, and $u \preceq uv$, $v \preceq uv$ yield $U \cdot V \subseteq U$ and $U \cdot V \subseteq V$. Thus $\Free(A)$ is a noncommutative incline (with $0 \ne 1$, and noncommutative whenever $|A| \ge 2$).

\begin{proposition}\label{prop:equiv}
For all integers $n, r, s \ge 0$, the inequality $X^r \le X^s$ holds for every $n \times n$ matrix $X$ over every unital incline with zero if and only if $\operatorname{Shortens}(\{0,\dots,n-1\}, r, s)$ holds. For $r, s \ge 1$, the same holds over all inclines.
\end{proposition}

\begin{proof}
For any matrix $X \in M_n(S)$, expanding the matrix power gives
\[(X^k)_{ij} = \sum_{W: i \xrightarrow{k} j} \prod_{e \in E(W)} x_e,\]
where the product is taken in order along $E(W)$.

($\Leftarrow$) If $E(W')$ is a subsequence of $E(W)$, repeated application of $ab \le a$ and $ab \le b$ (together with monotonicity of multiplication) yields $\prod_{e \in E(W)} x_e \le \prod_{e \in E(W')} x_e$. Assuming $\operatorname{Shortens}(\{0,\dots,n-1\}, r, s)$, every length-$r$ walk $W$ from $i$ to $j$ has a length-$s$ kept subwalk $W'$ from $i$ to $j$, so the term of $W$ is $\le$ the term of $W'$, which is $\le (X^s)_{ij}$. Taking the join over all $W$ gives $(X^r)_{ij} \le (X^s)_{ij}$.

($\Rightarrow$) Take $A = V \times V$ where $V = \{0,\dots,n-1\}$, and define the generic matrix $G \in M_n(\Free(A))$ by $G_{uv} = \{w \in A^* : (u,v) \text{ occurs in } w\}$. An induction on $k$ shows that for any word $w \in A^*$ and vertices $i, j \in V$,
\[
w \in (G^k)_{ij} \iff \text{there exists a walk } W' : i \xrightarrow{k} j \text{ with } E(W') \preceq w.
\]
Given any length-$r$ walk $W$ from $i$ to $j$, we have $E(W) \in (G^r)_{ij} \subseteq (G^s)_{ij}$, hence there exists a length-$s$ walk $W'$ from $i$ to $j$ with $E(W') \preceq E(W)$, i.e.\ a kept subwalk of length $s$. (For $r, s \ge 1$, restricting $\Free(A)$ to upward-closed subsets of nonempty words $A^+$ gives the same argument without $0$ or $1$.)
\end{proof}

Notice also the shift property: if $X^r \le X^s$ holds universally, then multiplying on the right by $X^t$ yields $X^{r+t} \le X^{s+t}$ for every $t \ge 0$.

\section{Lower bound: failure below \texorpdfstring{$n(n-1)$}{n(n-1)}}\label{sec:lower}

\begin{proposition}\label{prop:lower}
For every $n \ge 2$ and every $d \ge 1$, $\operatorname{Shortens}(\{0,\dots,n-1\}, n(n-1) - 1 + d, n(n-1) - 1)$ is false.
\end{proposition}

\begin{proof}
Identify the vertex set with $\Z/n\Z$. We use two kinds of directed edges: \emph{ordinary} edges $(x, x+1)$ (displacement $+1$) and \emph{skip} edges $(x, x+2)$ (displacement $+2$). Since $n \ge 2$, the condition $y = x + 2$ is disjoint from $y = x + 1$ in $\Z/n\Z$. For any walk $W'$ from $x$ to $y$ consisting exclusively of ordinary and skip edges, its total displacement in $\Z/n\Z$ satisfies
\begin{equation}\label{eq:disp}
y - x \equiv |W'| + \operatorname{skips}(W') \pmod{n},
\end{equation}
where $\operatorname{skips}(W')$ is the number of skip edges in $E(W')$.

Suppose for contradiction that $\operatorname{Shortens}(\Z/n\Z, s + d, s)$ holds with $s = n(n-1) - 1$.

First, consider the purely ordinary walk of length $s + d$ starting at $0$, which ends at $s + d \pmod n$. Any kept subwalk $W'$ of length $s$ uses only ordinary edges ($\operatorname{skips}(W') = 0$), so~\eqref{eq:disp} forces $s + d \equiv s \pmod n$, hence $n \mid d$.

Write $d = na$ with $a \ge 1$, and construct the walk $W$ starting at $0$ by:
\begin{enumerate}
\item taking $na - 1$ ordinary steps $0 \to 1 \to \dots \to -1$ (length $na - 1$, ending at $-1$);
\item followed by $n - 1$ \emph{rounds}, where for $r = 0, 1, \dots, n - 2$ the $r$-th round starts at $v_r = r - 1$, takes the single skip edge $(v_r, v_r + 2)$, and then takes $n - 1$ ordinary steps $v_r + 2 \to v_r + 3 \to \dots \to v_r + 1 = v_{r+1}$.
\end{enumerate}
Each round has length $n$, so $W$ has total length $(na - 1) + n(n-1) = s + d$, starts at $0$, ends at $v_{n-1} = n - 2 \equiv -2 \pmod n$, and contains exactly $n - 1$ skip edges in total.

Let $W'$ be a kept subwalk of $W$ of length $s = n(n-1) - 1$. Since $W'$ starts at $0$ and ends at $-2$,~\eqref{eq:disp} gives
\[-2 \equiv (n(n-1) - 1) + \operatorname{skips}(W') \equiv -1 + \operatorname{skips}(W') \pmod n,\]
so $\operatorname{skips}(W') \equiv -1 \pmod n$. Because $0 \le \operatorname{skips}(W') \le \operatorname{skips}(W) = n - 1$, we must have $\operatorname{skips}(W') = n - 1$: $W'$ retains \emph{every} skip edge of $W$.

Split $E(W') = O \cdot R$ where $O$ is a subsequence of the initial ordinary prefix and $R$ is a subsequence of the $n-1$ rounds. Then $R$ is a walk ending at $v_{n-1} = -2$ that contains all $n-1$ skip edges. We prove by induction on $m \ge 0$ that any walk $R$ whose edge list is a subsequence of $m$ consecutive rounds starting at $v$, ending at $v + m$, and containing all $m$ skip edges must satisfy $|R| \ge mn$ and start at $v$. For $m = 0$ this is immediate. For $m + 1$ rounds starting at $v$, the first skip edge $(v, v+2)$ must be the first edge of $R$ (otherwise at most $m$ skip edges remain); hence $R$ starts at $v$, followed by an ordinary subwalk $O_1$ of the $n-1$ ordinary edges after $(v, v+2)$, followed by a walk $R_1$ inside the remaining $m$ rounds starting at $v + 1$ and using all $m$ skip edges. By induction, $R_1$ starts at $v + 1$ and has $|R_1| \ge mn$. Thus $O_1$ is a purely ordinary walk from $v + 2$ to $v + 1$, so by~\eqref{eq:disp} we have $|O_1| \equiv -1 \pmod n$, forcing $|O_1| \ge n - 1$. Therefore $|R| = 1 + |O_1| + |R_1| \ge 1 + (n-1) + mn = (m+1)n$.

Applying this rigidity claim with $m = n - 1$ gives $|W'| \ge |R| \ge n(n-1) > s$, a contradiction.
\end{proof}

By the shift property, if $s < n(n-1)$ and $X^{s+d} \le X^s$ held universally for some $d \ge 1$, shifting by $k = n(n-1) - 1 - s \ge 0$ would yield $X^{n(n-1)-1+d} \le X^{n(n-1)-1}$, contradicting Propositions~\ref{prop:equiv} and~\ref{prop:lower}. This proves the ``only if'' direction of Theorem~\ref{thm:main}.

\section{Upper bound: shortening to length \texorpdfstring{$n(n-1)$}{n(n-1)}}\label{sec:upper}

To prove the ``if'' direction of Theorem~\ref{thm:main}, by the shift property it suffices to find a single positive integer $M$ such that $\operatorname{Shortens}(V, n(n-1) + M, n(n-1))$ holds for $|V| = n \ge 2$.

We use two elementary combinatorial facts:
\begin{itemize}
\item \textbf{(F1)} Every walk of length $n$ on $n$ vertices has $n+1$ vertex positions, so by the pigeonhole principle it contains a nonempty contiguous closed subwalk of length at most $n$. Taking a shortest such subwalk gives a \emph{simple} closed walk (all internal vertices distinct, length $d$ with $1 \le d \le n$).
\item \textbf{(F2)} Given any $d$ integers $c_1, \dots, c_d$, their prefix sums $0, c_1, c_1+c_2, \dots, c_1+\dots+c_d$ take $d+1$ values modulo $d$, so two agree modulo $d$; hence some nonempty contiguous block has sum divisible by $d$.
\end{itemize}

\begin{proposition}\label{prop:upper}
Let $n \ge 2$, $q = n(n-1) + 2$, and $M = n \cdot n! \cdot q \cdot n^{n+1}$. Then $\operatorname{Shortens}(V, n(n-1) + M, n(n-1))$ holds for any set $V$ with $|V| = n$.
\end{proposition}

\begin{proof}
Let $W$ be a walk of length $n(n-1) + M$ on $V$, starting at $s$ and ending at $e$. Set $L = n!$ (any positive multiple of $\operatorname{lcm}(1,\dots,n)$ works; $n!$ is convenient in the formalization) and $N = q \cdot n^{n+1}$.

\medskip\noindent\textbf{Step 1 (Extracting $q$ congruent copies of a simple cycle).}
For each $k \in \{0, 1, \dots, N - 1\}$, consider the length-$n$ window of $W$ starting at edge index $k \cdot nL$; these $N$ windows lie inside the first $nL \cdot N = M$ edges of $W$ and are pairwise disjoint. Each window visits $n+1$ vertices, so there are at most $n^{n+1}$ possible vertex tuples. By the pigeonhole principle, some vertex tuple repeats at least $q$ times, at indices $k_1 < k_2 < \dots < k_q$.

By (F1), that common length-$n$ vertex tuple contains a shortest nonempty contiguous closed subwalk $X$, say from local offset $a_0$ to $b_0$, with base vertex $v$ and length $d = b_0 - a_0 \in \{1, \dots, n\}$. Because $X$ is shortest, its vertices at offsets $0, 1, \dots, d-1$ are pairwise distinct. Cutting $W$ at the $q$ copies of $X$ writes
\[
W = A \cdot X \cdot G_1 \cdot X \cdot G_2 \cdots G_{q-1} \cdot X \cdot B,
\]
where $A$ goes from $s$ to $v$, $B$ goes from $v$ to $e$, and each gap $G_i$ is a closed walk at $v$. For each $i$, the distance between the starts of the $i$-th and $(i+1)$-st copies of $X$ is $(k_{i+1} - k_i) nL$, which is divisible by $d$ (since $d \mid n! = L$), so $d \mid |X| + |G_i|$ and hence $d \mid |G_i|$. Because $d \mid M$, the middle block $X G_1 \cdots G_{q-1} X$ has length divisible by $d$, whence
\begin{equation}\label{eq:cong}
|A| + |B| \equiv |W| = n(n-1) + M \equiv n(n-1) \pmod d.
\end{equation}
Deleting every closed gap $G_i$ yields the kept subwalk $A X^q B$ of $W$. Moreover, since $X$ is closed at $v$, $A X^t B$ is a kept subwalk of $A X^q B$ (and hence of $W$) for every $0 \le t \le q$.

\medskip\noindent\textbf{Step 2 (Shortening $A$ and $B$ to total length $n(n-1)$).}
We prove by strong induction on $m = |A| + |B|$ that whenever $A: s \to v$, $B: v \to e$, and $|A| + |B| \equiv n(n-1) \pmod d$, there exist walks $A', B'$ and an integer $t \in [0, q]$ such that $A' X^t B'$ is a kept subwalk of $A X^q B$ of exact length $n(n-1)$.

Write $|A| + |B| = n(n-1) + hd$ with $h \in \Z$.

\emph{Case 1: $h \le 0$.}
Then $t := -h$ satisfies $0 \le t \le td \le n(n-1) < q$, and $A X^t B$ is a kept subwalk of $A X^q B$ of length $|A| + |B| + td = n(n-1)$.

\emph{Case 2: $h \ge 1$, and either $d \le n - 1$ or $h \ge 2$.}
Partition $A$ from its start into $\lfloor |A|/n \rfloor$ disjoint length-$n$ windows, and $B$ from its start into $\lfloor |B|/n \rfloor$ disjoint length-$n$ windows. The total number of windows is
\[
\left\lfloor \frac{|A|}{n} \right\rfloor + \left\lfloor \frac{|B|}{n} \right\rfloor \ge \frac{|A| + |B| - 2(n-1)}{n} = n - 3 + \frac{hd + 2}{n}.
\]
We check that this integer is at least $d$ in every subcase:
\begin{itemize}
\item if $d \le n - 2$, then $n - 3 + (hd+2)/n > n - 3$, so the integer left-hand side is $\ge n - 2 \ge d$;
\item if $d = n - 1$, then $hd + 2 \ge n + 1 > n$, so the right-hand side is $> n - 2$, hence the left-hand side is $\ge n - 1 = d$;
\item if $d = n$ and $h \ge 2$, then $hd + 2 \ge 2n + 2 > 2n$, so the right-hand side is $> n - 1$, hence the left-hand side is $\ge n = d$.
\end{itemize}
Choose $d$ of these disjoint length-$n$ windows. By (F1), each window contains a nonempty closed subwalk of length in $\{1, \dots, n\}$. By (F2), a nonempty subset of these $d$ closed subwalks has total length $jd$ for some integer $j$ with $1 \le j \le n$. Deleting those closed subwalks from $A$ and $B$ yields kept subwalks $A_1$ of $A$ and $B_1$ of $B$ with $|A_1| + |B_1| = |A| + |B| - jd < m$ and $|A_1| + |B_1| \equiv n(n-1) \pmod d$. The induction hypothesis applied to $(A_1, B_1)$ finishes this case (since kept subwalks compose transitively).

\emph{Case 3: $d = n$ and $h = 1$.}
Here $|A| + |B| = n^2$. If $\lfloor |A|/n \rfloor + \lfloor |B|/n \rfloor \ge n$, we finish exactly as in Case~2. Otherwise write $|A| = \alpha n + a$ and $|B| = \beta n + b$ with $0 \le a, b < n$; since $\alpha + \beta < n$ and $a + b < 2n$, we must have $\alpha + \beta = n - 1$ and $a + b = n$ with $a, b \ge 1$.

Split $A = A_{\mathrm{pre}} \cdot A_0$ where $A_{\mathrm{pre}}$ has $\alpha$ disjoint length-$n$ windows and $|A_0| = a$, and split $B = B_0 \cdot B_{\mathrm{suf}}$ where $|B_0| = b$ and $B_{\mathrm{suf}}$ has $\beta$ disjoint length-$n$ windows. Note that $A_0$ ends at $v$ and $B_0$ starts at $v$, so the concatenated walk $A_0 B_0$ has length $a + b = n$. By (F1), $A_0 B_0$ contains a nonempty closed subwalk $C$ of length $\ell \in \{1, \dots, n\}$.

If $C$ lies entirely inside $A_0$ or entirely inside $B_0$, then together with one closed subwalk from each of the $\alpha + \beta = n - 1$ windows in $A_{\mathrm{pre}}$ and $B_{\mathrm{suf}}$ we obtain $n$ disjoint closed subwalks inside $A$ and $B$ not crossing the boundary $v$, and we conclude as in Case~2.

Otherwise $C$ strictly crosses the boundary $v$: writing $u$ for the base vertex of $C$, we have $A_0 = A_1 \cdot \alpha_1$ and $B_0 = \beta_1 \cdot B_1$, where $\alpha_1$ goes from $u$ to $v$, $\beta_1$ goes from $v$ to $u$, and $C = \alpha_1 \beta_1$ has length $\ell = |\alpha_1| + |\beta_1| \in \{1, \dots, n\}$. Collecting one closed subwalk from each of the $\alpha + \beta = n - 1$ windows in $A_{\mathrm{pre}}$ and $B_{\mathrm{suf}}$ together with $C$ gives $n$ closed subwalks, each of length in $\{1, \dots, n\}$. By (F2), a nonempty subset $S$ has total length $jn$ for some $1 \le j \le n$.
\begin{itemize}
\item If $C \notin S$, all selected closed subwalks lie inside $A_{\mathrm{pre}}$ and $B_{\mathrm{suf}}$; deleting them reduces $|A| + |B|$ by $jn$ and we apply the induction hypothesis.
\item If $C \in S$ and $j = 1$, delete the selected closed subwalks in $A_{\mathrm{pre}}$ and $B_{\mathrm{suf}}$, delete $\alpha_1$ from $A_0$, delete all $q$ copies of $X$ (taking $t = 0$), and delete $\beta_1$ from $B_0$. Because $A_1$ ends at $u$ and $B_1$ starts at $u$, the concatenation $A'_{\mathrm{pre}} A_1 B_1 B'_{\mathrm{suf}}$ is a valid kept subwalk of $A X^q B$ of length $n^2 - n = n(n-1)$.
\item If $C \in S$ and $j \ge 2$, recall that $X$ is a simple closed walk at $v$ of length $d = n = |V|$, so $X$ visits every vertex of $V$ exactly once. In particular, $X$ visits $u$, so we can split $X = x_1 \cdot x_2$ with $x_1 : v \to u$ and $x_2 : u \to v$ (and $|x_1| + |x_2| = n$). Inside $\alpha_1 X^j \beta_1 = (\alpha_1 x_1) \cdot (x_2 X^{j-2} x_1) \cdot (x_2 \beta_1)$, delete the closed subwalks $\alpha_1 x_1$ (at $u$) and $x_2 \beta_1$ (at $u$), retaining the walk $x_2 X^{j-2} x_1 : u \to u$ of length $(j - 1)n$ (note $j \le n \le q$). Combining this with the deletion of the remaining selected subwalks in $A_{\mathrm{pre}}$ and $B_{\mathrm{suf}}$ produces a kept subwalk $A'_{\mathrm{pre}} A_1 x_2 X^{j-2} x_1 B_1 B'_{\mathrm{suf}}$ of $A X^q B$ of length
\[
n^2 - jn + (j - 1)n = n(n - 1).
\]
\end{itemize}
This completes the induction and hence the proof of Proposition~\ref{prop:upper} and Theorem~\ref{thm:main}.
\end{proof}

\section{Formalization in Lean 4 and open questions}\label{sec:lean}

The entire proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:3x3} has been formalized in Lean~4~\cite{lean} with narrow Mathlib~\cite{mathlib} imports in the repository \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \texttt{a8e195c0b3bfb799a047e3f0eda08e14579fabd8}). The main exported declarations are:
\begin{itemize}\raggedright
\item \path{Incl.powLe_iff_shortens} (\path{Proofs/InclAlg.lean}): $\operatorname{PowLe}\,n\,r\,s \leftrightarrow \operatorname{Shortens}(\mathrm{Fin}\,n, r, s)$ via \path{Incl.FreeIncline} and \path{Incl.genMatrix}.
\item \path{Incl.not_shortens} (\path{Proofs/InclLower.lean}): Proposition~\ref{prop:lower} for all $n \ge 2$ and $d \ge 1$.
\item \path{InclUpper.exists_shortens} (\path{Proofs/InclUpper.lean}, assembled from \path{InclUtil.lean}, \path{InclUpper1.lean}, and \path{InclUpper2.lean}): Proposition~\ref{prop:upper} with explicit $M = n \cdot n! \cdot (n(n-1)+2) \cdot n^{n+1}$.
\item \path{Incl.max_order_index} and \path{Incl.not_powLe_eleven_five} (\path{Proofs/InclMain.lean}): Theorem~\ref{thm:main} (for $n \ge 2$) and Corollary~\ref{cor:3x3} ($\neg\,\operatorname{PowLe}\,3\,11\,5$).
\end{itemize}
\begin{sloppypar}
Running \texttt{lake build Proofs.Check.InclMain} verifies all five theorems with zero \texttt{sorry}, zero \texttt{native\_decide}, and no custom axioms; \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{sloppypar}

\medskip\noindent\textbf{Open question on the minimal universal period.}
Theorem~\ref{thm:main} establishes existence of some universal step $d = M > 0$ at the sharp threshold $s = n(n-1)$. In the commutative case, Han and Sin~\cite{hs} obtained the sharp step $d = 6 = \operatorname{lcm}(1,2,3)$ at $n = 3$. For noncommutative inclines, any universal $d$ at $s = n(n-1)$ must be divisible by every $k \in \{1, \dots, n\}$ (by considering pure $k$-cycles), hence by $L = \operatorname{lcm}(1, \dots, n)$. Preliminary finite-state search (not formalized in Lean) suggests that $\operatorname{Shortens}(\{0,\dots,n-1\}, n(n-1) + L, n(n-1))$ holds for $n = 2, 3, 4$, in particular $X^{12} \le X^6$ for $3 \times 3$ matrices. Determining whether $d = \operatorname{lcm}(1, \dots, n)$ always suffices at $s = n(n-1)$ remains open.

\section*{Acknowledgments}
This note and the accompanying Lean~4 formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}